\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\overline{\mathbb Q}}
\newcommand{\E}{\mathcal E}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\trdeg}{trdeg}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\hypersetup{
  pdftitle={Mahler's classification in the algebraic closure of the field of E-values},
  pdfauthor={Sayed Barez},
  pdfsubject={Transcendence measures for algebraic extensions of the field of E-values}
}
\title{Mahler's classification in the algebraic closure\\ of the field of \(E\)-values}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Every transcendental complex number algebraic over the field generated by
values of Siegel \(E\)-functions at algebraic points is an \(S\)-number in
Mahler's classification. We allow \(E\)-functions in the broad sense.
If \(m\) is the degree of the number over the field generated by the values
at \(1\) of rational-coefficient \(E\)-functions, its Mahler exponent
\(w_n\) is at most \((4m-2)n-1\), and its type is at most
\((\sqrt m+\sqrt{m-1})^2\). For a finite tuple in the same algebraic
closure, we also give a lower bound for nonzero polynomial values with an
exponent of order \(n^t\), where \(t\) is the transcendence degree of the
tuple. The proof combines simultaneous Pad\'e approximation for matrices
of \(E\)-values with an exterior product that controls the intersection
of the approximation space and the space of polynomial multiples.
\end{abstract}

\section{Introduction}

Let \(\E\) denote the ring of values of broad \(E\)-functions at algebraic
points, and let \(F=\Frac(\E)\). Write \(\E_0\) for the ring of values at
\(1\) of broad \(E\)-functions with rational Taylor coefficients and put
\(L=\Frac(\E_0)\). The ring assertions follow from closure under sums,
products and algebraic rescaling of the variable.

For a nonzero integer polynomial \(P\), let \(H(P)\) be the maximum
absolute value of its coefficients. For \(\lambda\in\C\), let
\(w_n(\lambda)\) be the supremum of the real \(w\) such that
\(0<|P(\lambda)|<H(P)^{-w}\) for infinitely many integer polynomials
of degree at most \(n\). The type is
\(w(\lambda)=\limsup_{n\to\infty}w_n(\lambda)/n\).
The \(S\)-numbers are those for which \(0<w(\lambda)<\infty\).

\begin{theorem}\label{thm:main}
Let \(\lambda\in\C\) be transcendental over \(\Q\) and algebraic over
\(F\). Then \(\lambda\) is algebraic over \(L\). Set
\(m=[L(\lambda):L]\). For all positive integers \(n\) and all integers
\(R>mn\),
\begin{equation}\label{eq:finite}
  w_n(\lambda)\le \frac{R(R-n)}{R-mn}-1.
\end{equation}
In particular,
\begin{equation}\label{eq:type}
  w_n(\lambda)\le (4m-2)n-1,\qquad
  w(\lambda)\le (\sqrt m+\sqrt{m-1})^2,
\end{equation}
and \(\lambda\) is an \(S\)-number.
\end{theorem}

\begin{theorem}\label{thm:tuple}
Let \(x=(x_1,\ldots,x_k)\in\C^k\) be a tuple whose coordinates are
algebraic over \(F\). Put \(t=\trdeg_{\Q}\Q(x)\). There is \(C_x>0\)
such that for every integer \(n\ge1\) there is \(c_{x,n}>0\) with
\[
  |P(x)|\ge c_{x,n} H(P)^{-C_x n^t}
\]
whenever \(P\in\Z[X_1,\ldots,X_k]\) has total degree at most \(n\)
and \(P(x)\ne0\).
\end{theorem}

Fischler and Rivoal proved that an \(E\)-value at an algebraic point
cannot be a \(U\)-number \cite[Corollary 3]{fr}. Adamczewski and
Faverjon conjectured that every transcendental \(E\)-value is an
\(S\)-number \cite[Conjecture 2.1, \(E\)-function case]{af}. Theorem
\ref{thm:main} proves this assertion on the algebraic closure of \(F\)
in \(\C\). Chudnovsky, Fischler and Rivoal obtained the sharp exponent
\(w_n=n\) for transcendental values at \(1\) of strict
rational-coefficient \(E\)-functions \cite[Corollary 7 and
Remark 1.2]{cfr}. Long obtained effective constants for the strict
rational linear independence measure and for irrationality bounds
for real roots in that setting
\cite[Theorem 1.2 and Proposition 7.1]{long}.
Our construction uses the homogeneous auxiliary variables and choice
of a stable space of maximal slope from \cite{cfr}, and the shifted
polynomial multiples of \cite[Section 3]{af}.

The powers of \(\lambda\) have coordinate rows over \(L\) in a basis of
\(L(\lambda)\). We construct integer linear combinations that are small
in every coordinate at once. Those combinations span a fixed subspace
that can be proper. The determinant argument works inside that
subspace, where contraction by integral linear forms produces an
integral exterior product for its intersection with the polynomial
multiples.

\section{Descent and differential systems}\label{sec:descent}

We use the broad growth conditions of \cite[Section 1]{lepetit}.
For \(f(z)=\sum_{j\ge0} a_j z^j/j!\) with coefficients in a number
field \(K\subset\C\), they require
\begin{equation}\label{eq:growth}
  \log\max\bigl(1,\max_{j\le N,\sigma}|\sigma(a_j)|\bigr)
      =o(N\log N),\qquad
  \log\operatorname{den}(a_0,\ldots,a_N)=o(N\log N).
\end{equation}
Here \(\sigma\) ranges over the embeddings of \(K\), and the denominator
is the least positive integer making all the indicated coefficients
integral. The series must satisfy a homogeneous linear differential
equation over \(\A(z)\). The growth bounds imply that the series is
entire. Sums, products, derivatives and algebraic rescaling preserve
these properties. In the factorial basis, products involve binomial
coefficients and derivatives shift the indices. Multiplication by a
Laurent polynomial over \(K\) also preserves the conditions when the
result is entire, since a shift of fixed size changes the factorial
normalization by factors or denominators of polynomial size in the
index. For a denominator bound through \(N\), the factors needed for
division by a fixed power of \(z\) are covered by a fixed power of
\(\operatorname{lcm}(1,\ldots,N+O(1))\), whose logarithm is \(O(N)\).
Differential closure under sums and products follows by taking the
finite-dimensional rational spans of the derivatives and of their
pairwise products, respectively.

Write \(\E_K=\{f(1): f\text{ is a broad }E\text{-function over }K\}\).
We have
\begin{equation}\label{eq:descent}
  \Frac(\E_K)=KL,\qquad F=\A L.
\end{equation}
To see this, take a rational basis \(\beta_1,\ldots,\beta_d\) of \(K\)
with trace-dual basis \(\gamma_1,\ldots,\gamma_d\). The rational series
\[
  g_j(z)=\sum_{\nu\ge0}\operatorname{Tr}_{K/\Q}(\gamma_j a_\nu)
                   \frac{z^\nu}{\nu!}
        =\sum_{\sigma:K\hookrightarrow\C}\sigma(\gamma_j) f^\sigma(z)
\]
is a broad \(E\)-function by the closure properties. The second
expression uses coefficientwise conjugation. The conjugate series
satisfy the conjugate differential equations, after extending the
embeddings to the field of coefficients of the equation. At each
coefficient \(f=\sum_j\beta_j g_j\). This proves the first equality,
since \(\Frac(\E_K)\) contains both \(K\) and \(L\). The value at any
algebraic argument \(\alpha\) is the value at \(1\) of \(f(\alpha z)\).
Taking the union over number fields gives the second equality.
In particular, \(F/L\) is algebraic, and their algebraic closures in
\(\C\) coincide.

\begin{lemma}\label{lem:system}
For any finite list of rational-coefficient broad \(E\)-functions there
is a column \(f\) of rational-coefficient broad \(E\)-functions and a
system
\[
  \partial_b f=S(z)f,\qquad
  \partial_b=z^b\frac{d}{dz},\qquad b\ge0,\quad S(z)\in M_q(\Q[z]),
\]
such that the functions on the list are
\(\Q[z,z^{-1}]\)-linear combinations of the entries of \(f\).
\end{lemma}

\begin{proof}
For each nonzero function on the list take its first \(u\) derivatives,
starting with order zero, where \(u\) is its minimal differential order
over \(\Q(z)\). A differential relation over \(\A(z)\) for a
rational-coefficient series descends to \(\Q(z)\). Indeed, clear
denominators and expand its polynomial coefficients in a rational
basis of a finite extension of \(\Q\). The corresponding relations
over \(\Q[z]\) vanish coefficientwise, with at least one nontrivial
relation. Thus the column of \(u\) derivatives is independent over
\(\A(z)\) and satisfies a first-order system there.

By Lepetit's broad desingularization theorem
\cite[Theorems 12 and 13]{lepetit}, each such column is a polynomial
matrix over \(\A\) times a column of broad \(E\)-functions satisfying a
system over \(\A[z,z^{-1}]\). The Laurent module spanned by the entries
of this latter column is stable under differentiation. Hence the
\(\A[z,z^{-1}]\)-module generated by all derivatives of the original
list is contained in a finitely generated module over that ring.
It is finitely generated by noetherianity. A finite subset of the
original derivatives then suffices as generators. The same subset
generates the module over \(\Q[z,z^{-1}]\). For any relation expressing
a derivative in terms of that subset, expand the Laurent coefficients
in a rational basis containing \(1\) and use the component at \(1\)
in that basis.

Over \(\Q[z,z^{-1}]\) this is a finitely generated torsion-free module
over a principal ideal domain. Choose a basis and multiply all its
members by one power of \(z\) to make them entire. The basis still
consists of Laurent combinations of broad \(E\)-functions and hence
its entries are broad \(E\)-functions. The basis column satisfies a
system over \(\Q[z,z^{-1}]\), by stability under differentiation.
Clear negative powers in the system matrix to obtain the displayed
system.
\end{proof}

\section{Simultaneous Pad\'e approximation}\label{sec:pade}

We use the maximum norm on vectors and matrices. Constants in estimates
in this section can depend on the fixed input matrix and the chosen
slack.

\begin{lemma}\label{lem:pade}
Suppose that \(\Theta\) is an \(R\times m\) matrix over \(L\), with
\(R>m\), and that its rows are linearly independent over \(\Q\).
For every \(\epsilon>0\) there is a nonzero subspace \(V\subseteq\Q^R\)
such that for every sufficiently large real \(Q\) it has a basis of
rows \(v\in\Z^R\) satisfying
\begin{equation}\label{eq:small}
  \|v\|\le Q^{1+\epsilon},\qquad
  \|v\Theta\|\le Q^{1-R/m+\epsilon}.
\end{equation}
The subspace \(V\) is independent of \(Q\).
\end{lemma}

\begin{proof}
\textbf{The differential module.}
Clear a common denominator in \(\E_0\) and use Lemma
\ref{lem:system}. After this multiplication the entries are of the form
\(\theta_{ij}=c_{ij} f(1)\) with \(c_{ij}\in\Q^{1\times q}\).
Multiplication by the fixed denominator preserves independence and
changes the second bound of \eqref{eq:small} by a fixed factor. We
can absorb that factor at the end by taking smaller slack.
Write \(A_0=\Q[z]\). Introduce a row \(t_{ij}\) of \(q\) indeterminates
for each pair \((i,j)\). Extend \(\partial_b\) to \(A_0[t]\) by
\(\partial_b t_{ij}=-t_{ij}S\). Let \(\Phi\) be the analytic matrix
germ at \(1\) satisfying
\(\partial_b\Phi=-\Phi S\) and \(\Phi(1)=I_q\). Its Taylor coefficients
at \(1\) are rational by the differential equation. Substitution
\(\tau(t_{ij})=c_{ij}\Phi\) is a differential map to \(\Q[[z-1]]\).

For each \(l\ge0\) let \(B_l\) be the homogeneous part of degree \(l\)
in \(t\), quotiented by the kernel of \(\tau\) on that part.
Each \(B_l\) is a finite free \(A_0\)-module by torsion-freeness.
It has positive rank \(H_l\), since at least one variable has nonzero
image. The ranks grow at most polynomially by the monomial count.
Thus for every \(\eta>0\) we may choose \(l\) with
\[
             \frac{R H_l}{m H_{l+1}}\ge \frac Rm-\eta .
\]
Otherwise the ranks would grow by a fixed factor greater than one at
every sufficiently large step.

Let \(\mathcal O\) be the ring of entire functions, and use
\(W=B_l^{\oplus R}\) with the induced differentiation. Define
\(\chi:W\longrightarrow (B_{l+1}\otimes_{A_0}\mathcal O)^m\) by
\[
    \chi(U)_j=\sum_{i=1}^R(t_{ij}f(z))U_i .
\]
Multiplication between degrees is well defined because \(\tau\) is a
ring map. The map \(\chi\) intertwines the derivations by
\(\partial_b(t_{ij} f(z))=0\). Applying the analytic extension of
\(\tau\) at \(1\) to all components gives
\[
       \tau(\chi(U))=(\tau(U_1),\ldots,\tau(U_R))\Theta ,
\]
using \(\Phi(z)f(z)=f(1)\). Independence of the rows of \(\Theta\)
and comparison of rational Taylor coefficients show that
\(\chi(U)=0\) for \(U\in W\) implies \(U=0\).

Among the nonzero stable subspaces of \(\Q(z)\otimes_{A_0} W\), choose
one maximizing \(r/e\), where \(r\) is its dimension over \(\Q(z)\)
and \(e\) is the rank of its image under \(\chi\) after scalar
extension to \(\C((z))\). Break ties by minimizing \(r\).
Indeed \(e>0\) by injectivity on \(W\), and the possible pairs
\((r,e)\) form a finite set. Comparing with all of \(W\) gives
\(r/e\ge R/m-\eta\). Intersect the chosen subspace with \(W\) and fix
an \(A_0\)-basis \(C_1,\ldots,C_r\) of that stable lattice. On its
coefficient columns, the operator is \(\nabla=\partial_b+A(z)\)
for \(A(z)\in M_r(\Q[z])\). In bases of \(B_{l+1}\) the map \(\chi\)
on this lattice is represented by a matrix \(\Psi(z)\) of broad
\(E\)-functions with rational coefficients. To see this, express the
products of the \(B_l\)-basis vectors and the variables in the
\(B_{l+1}\)-basis over \(A_0\), and multiply the resulting polynomial
entries by the coordinates of \(f\).

\medskip
\noindent\textbf{Vanishing at zero.}
Choose \(\kappa<r/e\) sufficiently close to \(r/e\) and greater
than every strictly smaller possible slope in the chosen subspace.
For each large integer \(M\), set \(J=\lfloor\kappa M\rfloor\).
Choose \(e\) independent rows of \(\Psi\). Requiring their products
with
\[
             P(z)=\sum_{\nu<M}p_\nu z^\nu/\nu!
\]
to vanish through the first \(J\) Taylor coefficients imposes \(eJ\)
linear equations in \(rM\) rational unknowns. In the factorial basis
the entries involve binomial coefficients and the coefficients of
\(\Psi\) through degree \(J-1\). Thus the denominators can be cleared
with all resulting integer entries bounded by
\(\exp(o(M\log M))\), by \eqref{eq:growth}. The ratio of the number
of equations to the excess of the number of variables stays bounded
because \(e\kappa<r\). The integer pigeonhole principle gives a
nonzero solution with \(p_\nu\in\Z^r\) and
\(\max_\nu\|p_\nu\|\le\exp(o(M\log M))\). In fact, for \(u\)
equations in \(v>u\) variables with entries bounded by \(B\), the
box \([0,T]^v\) has more points than images as soon as
\((T+1)^v>(2vBT+1)^u\).

Solving for the other rows using a fixed nonzero \(e\)-minor of
\(\Psi\) shows that every entry of \(\Psi P\) vanishes to order at
least \(J-O(1)\). For any fixed disk about zero this gives
\begin{equation}\label{eq:tail}
       \sup\|\Psi P\|\le \exp(-\kappa M\log M+o(M\log M)).
\end{equation}
Indeed the factorial coefficients of index \(u\) are bounded by
\(\exp(o(M\log M)+O(u)+o(u\log u))\) from the binomial product
formula. Divide by \(u!\), include the fixed radius to the power
\(u\), and sum for \(u\ge J-O(1)\). For any fixed small \(\rho>0\),
the summands after the common \(\exp(o(M\log M))\) factor are bounded
by \(\exp(-(1-\rho)u\log u)\) for sufficiently large \(u\).
Letting \(\rho\) tend to zero gives \eqref{eq:tail}.

\medskip
\noindent\textbf{Independence of derivatives.}
We first show that polynomial bases of the \(\nabla\)-stable rational
subspaces can be chosen with degrees bounded solely in terms of
the fixed system. Here a polynomial basis means a basis over
\(\Q(z)\) with polynomial entries. On a disk about \(1\), let \(G\)
be an invertible analytic fundamental matrix of \(\nabla G=0\).
For a stable rational subspace of dimension \(h\), its fibers are of
the form \(G(z)U_0\), for a constant \(h\)-plane \(U_0\), on an
ordinary open subset where a rational basis is defined. This follows
from the induced differential system in that basis and uniqueness of
parallel transport. Its Pl\"ucker coordinate ratios are therefore
ratios of elements of the fixed complex span of the \(h\)-minors
of \(G\). Such ratios, when rational in \(z\), have bounded degree.
To verify this, choose a basis for the \(\C(z)\)-span of those minors
as meromorphic germs at \(1\). In these coordinates, clear a single
common denominator in the finitely many minors. Each numerator
and denominator of a Pl\"ucker ratio then has polynomial coordinates
of bounded degree. In any coordinate where the denominator is
nonzero, the rational ratio equals the quotient of the two
polynomial coordinates. For a subspace defined over \(\Q(z)\), the
reduced ratios are over \(\Q(z)\) and their degrees do not change on
extending coefficients to \(\C\). A graph basis in a nonvanishing
Pl\"ucker chart and clearing its denominators prove the claim.

Let \(P_j=\nabla^jP\) and let \(H\) be their span over \(\Q(z)\), of
dimension \(h\). The first \(h\) columns form a basis, since the first
dependence makes the preceding span stable. Write
\((P_0,\ldots,P_{h-1})=U_H T\) with \(U_H\) a bounded-degree
polynomial basis matrix and \(T\) a square rational matrix.
Inverting a nonzero \(h\)-minor of \(U_H\) bounds the pole order of
every entry of \(T\) at \(0\) by a fixed constant. Let \(e_H\)
be the rank of \(\Psi U_H\) over \(\C((z))\).
Choose a nonzero \(e_H\)-minor. Its vanishing order is uniformly
bounded. Indeed, all such minors lie in the fixed finite-dimensional
complex space spanned by bounded-degree polynomial multiples of
minors of \(\Psi\), by the Cauchy--Binet formula. The order filtration
on a finite-dimensional space of analytic germs eventually vanishes.

Complete the selected \(e_H\) rows of \(\Psi U_H\) by coordinate
rows to an \(h\times h\) matrix \(D_0\) whose determinant is the
minor up to sign. The first \(e_H\) rows of \(D_0T\) vanish to order
at least \(J-O(1)\), since \(\chi\) intertwines the derivations and
at most \(h-1\) applications were made. Its remaining rows have
bounded pole orders. Taking determinants, and accounting for the
bounded order of \(\det D_0\), gives
\(\ord_0\det T\ge e_H J-O(1)\).
Every nonzero \(h\)-minor of \((P_0,\ldots,P_{h-1})\) therefore has
at least that order, and degree at most \(hM+O(1)\). Consequently
\begin{equation}\label{eq:order}
                    e_H J\le hM+O(1).
\end{equation}
All constants are uniform in \(P\) and \(M\). Since \(e_H>0\),
\eqref{eq:order} rules out \(h/e_H<r/e\) for large \(M\) by the choice
of \(\kappa\). The minimal-rank choice among maximizers forces \(h=r\).
For \(D_P=\det(P_0,\ldots,P_{r-1})\) the same argument gives
\[
       D_P\ne0,\qquad k_0:=\ord_1 D_P\le (r-e\kappa)M+O(1)
\]
by subtracting the lower bound on its order at \(0\) from its degree.

\medskip
\noindent\textbf{Specialization and heights.}
The columns \(P_j(1)\) for \(0\le j<r+k_0\) span \(\Q^r\).
To see this, \(\partial_b^{k_0}D_P(1)\) is nonzero because
\(z^b=1\) at \(1\). By the product rule, differentiating a determinant
of \(r\) such columns replaces one column at a time by its successor
and subtracts \(\operatorname{tr}(A)\) times the determinant.
After \(k_0\) differentiations some determinant among the indicated
columns must be nonzero at \(1\).

For \(U_j=\sum_{\nu=1}^r(P_j)_\nu C_\nu\), define
\[
                 v_j=(\tau((U_j)_i)(1))_{1\le i\le R}.
\]
These vectors span the image \(V\) of the fixed map
\(\Q^r\to\Q^R\) given by evaluating the basis tuples \(C_\nu\).
This image is nonzero. If it were zero, every tuple in the stable
lattice would have zero component evaluations at \(1\), as would all
its iterated derivatives. Since \(\partial_b\) generates the same
vanishing conditions on jets at \(1\) as \(d/dz\), all the component
germs of every tuple would vanish. This contradicts the definition
of \(B_l\) and the nonzero rank \(r\).

Choose a fixed positive integer \(D_1\) clearing the denominators of
the map \(\Q^r\to V\) and the coefficients of \(A(z)\).
Then \(b_j=D_1^{j+1}(M-1)!\,v_j\) is integral. Write \(Q_M=M^M\).
The degree of \(P_j\) is \(M+O(j+1)\), and each application of
\(\nabla\) multiplies its coefficient sum norm by at most
\(O(M+j+1)\). The starting coefficient sum norm is
\(\exp(o(M\log M))\). Therefore for \(0\le j<r+k_0\),
\begin{equation}\label{eq:rowheight}
                   \|b_j\|\le Q_M^{1+(r-e\kappa)+o(1)}.
\end{equation}
On a fixed small disk about \(1\), evaluation by \(\tau\) on a basis
of \(B_{l+1}\) is a bounded analytic linear map. The analytic vector
obtained from \(\Psi P\) by this map has sup norm bounded by
\eqref{eq:tail}, applied on a disk about zero containing the small
disk. Its \(j\)th \(\partial_b\)-derivative at \(1\) equals
\(v_j\Theta\). Cauchy's inequality on \(j\) nested disks, each
shrinking by a fixed constant divided by \(j\), bounds the
differentiation cost by \((Cj)^j\) for \(j\ge1\).
Using \(j\le(r-e\kappa)M+O(1)\) and the scaling to \(b_j\) gives
\begin{equation}\label{eq:rowvalue}
                   \|b_j\Theta\|\le Q_M^{1-\kappa+(r-e\kappa)+o(1)}.
\end{equation}

First take \(\eta\) small, then take \(\kappa\) sufficiently close to
\(r/e\) from below. Equations \eqref{eq:rowheight} and
\eqref{eq:rowvalue} prove the required bounds, with smaller slack,
at the scales \(Q_M\), on a basis chosen from the spanning rows.
Finally \(\log Q_{M+1}/\log Q_M\) tends to \(1\).
For \(Q_M\le Q<Q_{M+1}\) use the preceding scale \(Q_M\) and absorb
the change in exponent into the remaining slack. This also absorbs
the original common denominator factor. The chosen differential
lattice and its image \(V\) were fixed before \(M\) varied.
\end{proof}

\section{The determinant in the approximation space}\label{sec:wedge}

\begin{proposition}\label{prop:comparison}
Let \(u_1,\ldots,u_R\in\C\) be linearly independent over \(\Q\).
Assume that they lie in a vector space over \(L\) of dimension
\(m<R\). Let \(\ell:\Q^R\to\C\) be the linear form with
\(\ell(p)=\sum_i p_i u_i\). Fix \(1\le s\le R\) with
\(R>m(R-s)\), and fix a constant \(C_0>0\). Suppose \(H,Y>0\) with
\(H\ge1\), and that there are \(s\) independent integral rows
\(p_1,\ldots,p_s\) with
\(\|p_i\|\le C_0 H\) and \(|\ell(p_i)|\le C_0 Y\).
For every \(\epsilon'>0\), there is \(c>0\) such that, for
sufficiently large \(H\),
\begin{equation}\label{eq:comparison}
            Y\ge c H^{-\left(\frac{Rs}{R-m(R-s)}-1+\epsilon'\right)}.
\end{equation}
The constant and the height threshold are independent of the rows
and of \(Y\).
\end{proposition}

\begin{proof}
Use the \(L\)-coordinates of the \(u_i\) as the rows of a matrix
\(\Theta\) in Lemma \ref{lem:pade}. Its rows are independent over
\(\Q\). Fix the slack \(\epsilon>0\) for the moment, and use the
resulting fixed subspace \(V\) and the bases given by the lemma.
Each auxiliary basis row \(v\) satisfies
\(|\ell(v)|\ll Q^{1-R/m+\epsilon}\), since the \(L\)-basis consists
of fixed complex numbers.

Put \(U=\langle p_1,\ldots,p_s\rangle_{\Q}\),
\(u=\dim(U\cap V)\), \(t_0=\dim V\), and \(b_0=t_0-u\).
Restriction to \(V\) of the quotient map modulo \(U\) gives
\(b_0\le R-s\). Fix an integral basis over \(\Q\) of the
annihilator of \(V\) in the dual of \(\Q^R\), and choose \(s-u\)
members whose restrictions are independent on \(U\). Their common
kernel on \(U\) is \(U\cap V\). Contract \(p_1\wedge\cdots\wedge p_s\)
successively with these members, using interior multiplication of an
exterior product by a linear form. This produces a nonzero vector
\(B\in\bigwedge^u(U\cap V)\) by expressing the wedge in a basis of
\(U\) adapted to those restrictions. Its coordinates are integral,
and
\[
          \|B\|\ll H^s,\qquad
          \|\iota_\ell B\|\ll H^{s-1}Y .
\]
For the latter bound, commute the contraction by \(\ell\) past the
other contractions, changing only a sign. Applying it first inserts
one factor \(\ell(p_i)\) in each term. When \(u=0\), \(B\) is a
nonzero scalar whose contraction is zero. The bounds are uniform
because the annihilator basis is fixed.

Choose \(b_0\) auxiliary rows to complete \(B\) to a nonzero wedge
\(D=B\wedge v_1\wedge\cdots\wedge v_{b_0}\) on
\(\bigwedge^{t_0}V\). Its coordinates are integers, so
\(\|D\|\ge1\). On the fixed line \(\bigwedge^{t_0}V\),
contraction by \(\ell\) is nonzero since \(\ell\) kills no nonzero
rational row. Thus \(\|D\|\ll\|\iota_\ell D\|\). Contracting each
factor in turn yields
\[
  1\ll H^{s-1}Y Q^{b_0(1+\epsilon)}
          +H^sQ^{b_0(1+\epsilon)-R/m}.
\]
If \(b_0=0\) the second term can be omitted. For \(R=s\) the first
term suffices. Otherwise put \(k=R-s>0\), replace \(b_0\) by \(k\) on
the right, and take \(\epsilon\) sufficiently small that
\(R/m>k(1+\epsilon)\). Set \(Q=H^\alpha\) with
\[
                    \alpha>\frac{s}{R/m-k(1+\epsilon)}.
\]
The second term tends to zero, so
\(Y\gg H^{-(s-1+\alpha k(1+\epsilon))}\).
Letting \(\epsilon\) tend to zero and \(\alpha\) tend to the
threshold allows any exponent larger than
\(s-1+sk/(R/m-k)=Rs/(R-mk)-1\). This proves
\eqref{eq:comparison}. The space \(V\) is fixed for each chosen
slack, which is all the estimate requires.
\end{proof}

\section{Proofs of the transcendence measures}

\begin{proof}[Proof of Theorem \ref{thm:main}]
The equality \eqref{eq:descent} proves that \(m\) is finite. Fix
\(n\ge1\) and an integer \(R>mn\). Use the sequence
\((1,\lambda,\ldots,\lambda^{R-1})\) as the \(u_i\) of Proposition
\ref{prop:comparison}, taking \(L(\lambda)\) as the ambient
\(L\)-space. These powers are independent over \(\Q\) by
transcendence. For \(0\ne P\in\Z[T]\) with \(\deg P\le n\), the
coefficient rows of \(T^iP(T)\), \(0\le i<R-n\), are independent and
lie in \(\Z^R\). Their norms are \(H(P)\) and their values under
\(\ell\) are \(\lambda^i P(\lambda)\). The proposition with
\(s=R-n\) and \(Y=|P(\lambda)|\) bounds \(w_n(\lambda)\) by
\eqref{eq:finite}, since the slack in the exponent can be arbitrarily
small and bounded height involves only finitely many polynomials.

Taking \(R=2mn\) proves the first estimate in \eqref{eq:type}.
For each \(v>m\), choose integers \(R\) with \(R/n\to v\) as
\(n\to\infty\). We obtain
\[
                    w(\lambda)\le \frac{v(v-1)}{v-m}.
\]
For \(m>1\) the minimum is attained at \(v=m+\sqrt{m(m-1)}\),
giving the second estimate in \eqref{eq:type}. For \(m=1\) use
\(v\downarrow1\), or take \(R=n+1\) in \eqref{eq:finite}.

To prove positivity, fix \(n\ge2\). The \((H+1)^{n+1}\) sums
\(\sum_{j=0}^n a_j\lambda^j\), \(0\le a_j\le H\), are distinct and
lie in a square of side \(O_\lambda(H)\) for fixed \(n\). Partition
the square into fewer than \((H+1)^{n+1}\) equal cells of side
\(O_{\lambda,n}(H^{-(n-1)/2})\). A difference in one cell yields a
nonzero polynomial value of this size with height at most \(H\).
As \(H\to\infty\) these polynomials cannot lie in a finite set.
It follows that \(w_n(\lambda)\ge(n-1)/2\), hence
\(w(\lambda)\ge1/2\). For real \(\lambda\), the same argument with
intervals gives \(w_n(\lambda)\ge n\). In particular the upper
bound is attained when \(m=1\), since \(L\subset\mathbb R\).
\end{proof}

\begin{corollary}\label{cor:irrationality}
Let \(K\) be a number field of degree \(d\) containing the Taylor
coefficients of a broad \(E\)-function \(f\) and an algebraic argument
\(\alpha\). If \(f(\alpha)\) is real and irrational, its irrationality
exponent is at most \(4d-2\).
\end{corollary}

\begin{proof}
By \eqref{eq:descent}, \(\lambda=f(\alpha)\in KL\), so
\([L(\lambda):L]\le d\). In the transcendental case use
\(\mu(\lambda)=w_1(\lambda)+1\) and \eqref{eq:type}. The identity
uses \(q\lambda-p=q(\lambda-p/q)\) and the comparability of \(q\) and
\(H(qT-p)\) in approximations tending to \(\lambda\).
If \(\lambda\) is algebraic, the function
\((f(\alpha z)-\lambda)/(z-1)\) is a broad \(E\)-function by
\cite[Proposition 18]{lepetit}, including the case when the numerator
is identically zero. Its coefficientwise conjugate by any
automorphism of \(\A\) fixing \(K\) is entire. Evaluating the
conjugate identity at \(1\) gives \(\sigma(\lambda)=f(\alpha)\).
Thus \(\lambda\in K\) and Liouville's inequality gives
\(\mu(\lambda)\le d\).
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:tuple}]
For \(t=0\) apply the algebraic norm in a fixed number field
containing \(x\). For each \(n\), a fixed denominator clears all
monomials of degree at most \(n\), and the conjugate values of the
resulting integral element are \(O_{x,n}(H(P))\). The norm gives
the required estimate with a degree-independent exponent.

Suppose \(t>0\), and set \(m=[L(x):L]\). For \(D\ge0\), let \(h(D)\)
be the dimension over \(\Q\) of the span of the monomials of total
degree at most \(D\) in \(x\). If \(D\ge n\), choose monomial bases
of the two spaces in degrees \(D\) and \(D-n\), and put
\(R=h(D)\), \(s=h(D-n)\). Use the basis of the first space as the
\(u_i\) of Proposition \ref{prop:comparison}, with \(L(x)\) as the
ambient \(L\)-space. For any \(P(x)\ne0\), multiply the second
basis by \(P(x)\) and express the products in the first basis.
The rows are independent by injectivity of multiplication in
\(\C\). They become integral after multiplication by a fixed
integer, because there are only finitely many monomials through
degree \(D\) to express in the first basis. Their norms are
\(O_{x,D,n}(H(P))\) and their values under \(\ell\) are
\(O_{x,D,n}(|P(x)|)\). We may therefore use
\eqref{eq:comparison} when \(R>m\) and \(R>m(R-s)\).

By the Hilbert polynomial theorem,
\(h(D)=c_xD^t+O_x(D^{t-1})\) for \(c_x>0\). Indeed \(h(D)\) is the
Hilbert function of the homogeneous coordinate ring of the
projective closure of the rational locus of \(x\). Its dimension
as a graded ring is \(t+1\): the ring embeds in \(\Q(x)[Z]\), is
generated by \(Z,x_1Z,\ldots,x_kZ\), and has fraction field
\(\Q(x)(Z)\). Choose a fixed integer \(a>1\) with
\(m(1-(1-1/a)^t)<1\). Taking \(D=an\) shows that for large \(n\),
\[
               R-m(R-s)\gg_x R,\qquad R=O_x(n^t).
\]
Thus \eqref{eq:comparison} yields the bound with exponent
\(C_x n^t\). For each of the finitely many small \(n\), enlarge
\(D\) until the two strict inequalities hold, using the same Hilbert
polynomial with \(n\) fixed. Increase \(C_x\) to cover the resulting
finite set of exponents. For each \(n\), absorb the finitely many
nonzero evaluations at bounded height by decreasing \(c_{x,n}\).
\end{proof}

\end{document}